\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.6cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Global quasiconformal dimension reduction of planar digit sets},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Quasiconformal maps, Sierpinski carpet, Hausdorff dimension, Assouad dimension}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Quasiconformal dimension reduction of digit sets]{Global quasiconformal dimension reduction of planar digit sets}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}

\newcommand{\diam}{\operatorname{diam}}

\newcommand{\dA}{\,\mathrm dA}

\begin{document}
\begin{abstract}
We construct globally defined planar quasiconformal homeomorphisms of arbitrarily small positive Beltrami norm that strictly reduce the Assouad dimension of the standard Sierpi\'nski carpet. More generally, for planar equal-ratio digit sets we obtain matching first-order expansions of the optimal Hausdorff and Assouad dimensions, compute the coefficient as a limit of averaged chord kernels, and classify exactly the digit patterns for which this coefficient vanishes and no quasiconformal dimension reduction is possible.
\end{abstract}
\maketitle

\section{Introduction}
The distortion of the Hausdorff dimension of a set under quasiconformal maps is one of the central questions connecting fractal geometry to complex analysis. As surveyed by Tyson \cite{Tyson}, Gehring's higher-integrability theorem and Astala's sharp planar distortion result concern bounds on the distortion of arbitrary sets under a prescribed maximal dilatation. A related, but different, optimization problem fixes the set and asks how far its dimension can be reduced by choosing a map; Pansu's conformal dimension is the abstract metric analogue. The distinction is important for a fractal containing many curves or meeting its own copies along their boundaries: a quasisymmetric deformation of the fractal need not extend to a homeomorphism of the surrounding plane.

In this paper the optimization is over genuinely ambient maps, and the small-distortion regime is part of the question. Rather than using general distortion estimates, which do not distinguish different digit patterns with the same dimension, we seek a first-order invariant that depends on the arrangement of the retained squares. Such an invariant must simultaneously control typical address lengths (Hausdorff dimension) and all local descendants at arbitrary scales (Assouad dimension). The theorem below identifies the same derivative for both observables and specifies exactly the patterns obstructing any strict ambient reduction.

Let $b\ge2$ be an integer and $D\subset\{0,\ldots,b-1\}^2$ a nonempty digit set. View the plane as $\mathbb C$ and write $Q=[0,1]^2$. The equal-ratio digit set $F$ is the compact attractor of the maps $S_d(z)=(z+d)/b$, $d\in D$. Set $m=|D|$; throughout the main analysis we assume $1<m<b^2$ (the trivial cases $m=1$ and $m=b^2$ are recorded at the end of Section~6). Its Hausdorff and Assouad dimensions are both $s=\log m/\log b$.

For $0\le k<1$, denote by $d_H(k)$ and $d_A(k)$ the infima of $\dim_H f(F)$ and $\dim_A f(F)$ over all orientation-preserving quasiconformal homeomorphisms $f:\mathbb C\to\mathbb C$ with $\|\mu_f\|_\infty\le k$, where $\mu_f=\bar\partial f/\partial f$ is the Beltrami coefficient. The maximal distortion bound is $(1+k)/(1-k)$. Allowing orientation reversal does not change the infima, by postcomposition with a plane reflection.

The particular question of strict reduction for the standard Sierpi\'nski carpet is raised by Tyson \cite[p.~17, before Example~5.9]{Tyson}. He surveys the strict decrease of the abstract conformal Assouad dimension due to Keith--Laakso, the equality of the abstract conformal Hausdorff and Assouad dimensions for the carpet, and bounds by Kwapisz. The question here concerns a different infimum: the image must come from a quasiconformal homeomorphism of the entire original plane. Tyson and Wu \cite{TW} give ambient dimension reduction for the Sierpi\'nski gasket and certain other self-similar examples; the unrestricted ambient infimum is also known to be zero for Euclidean sets of dimension below one, as discussed by Tyson using Kovalev's result \cite{Kovalev}.  Recent work of Anttila \cite{Anttila} constructs quasisymmetric metrics for nonuniform Bedford--McMullen carpets without a full column, while Chen--Jiao--Qiu \cite{CJQ} and Wang--Wen--Zhou \cite{WWZ} study non-attainment of the abstract Ahlfors regular conformal dimension of the standard carpet. In contrast to abstract metric deformations, the present paper stays within the ambient conformal gauge of planar quasiconformal homeomorphisms, establishing both the optimal small-$k$ expansion and a complete rigidity classification for equal-ratio planar digit sets.

Our coefficient is defined using the bottom-edge chord endpoints $x_w=S_w(0)$ and $y_w=S_w(1)$ of the digit square $Q_w=S_w(Q)$, where $w$ is a finite address. For constant-coordinate patterns we first translate the digit system to make its constant coordinate $(b-1)/2$; this leaves the dimension infima unchanged. The words and their associated maps in the following formula refer to that centered system. For $n\ge1$ put
\begin{equation}\label{An}
 A_n(\xi)=m^{-n}\sum_{|w|=n}\frac1{(\xi-x_w)(\xi-y_w)}
                   -\frac1{\xi(\xi-1)},\qquad
 \gamma=\lim_{n\to\infty}\frac1{\pi n}\int_{\mathbb C}|A_n(\xi)|\dA(\xi).
\end{equation}
We prove in Section~2 that the limit defining $\gamma$ exists and is finite.

\begin{theorem}\label{main}
For every such planar digit set, as $k\downarrow0$,
\[
 d_H(k)=s-\frac{s\gamma}{\log b}k+O_D(k^2),\qquad
 d_A(k)=s-\frac{s\gamma}{\log b}k+O_D(k^2).
\]
The same single family of normalized quasiconformal maps realizes both infima to the displayed first-order precision. The coefficient $\gamma$ is nonnegative and vanishes if and only if $D$ is a union of complete rows, a union of complete columns, or exactly one complete main or opposite diagonal. In these exceptional cases no quasiconformal homeomorphism of the plane lowers the Hausdorff dimension, even without a prescribed distortion bound.
\end{theorem}

\begin{corollary}[Standard Sierpi\'nski carpet]\label{carpet}
For the standard Sierpi\'nski carpet $\mathcal S$ with $b=3$ and the middle digit removed, $\gamma>0$. For every sufficiently small $k>0$ there is a globally defined quasiconformal homeomorphism $f_k:\mathbb C\to\mathbb C$ with $\|\mu_{f_k}\|_\infty\le k$ and
\[
 \dim_H f_k(\mathcal S)\le\dim_A f_k(\mathcal S)<\frac{\log8}{\log3}.
\]
Both optimal dimension infima have the expansion in Theorem~\ref{main}, with $s=\log8/\log3$.
\end{corollary}

The same expansion follows for any dimension between the Hausdorff and full Assouad dimensions, with the corresponding ambient infimum. Whether these infima are attained at positive $k$, and whether the unrestricted ambient infimum coincides with the abstract conformal dimension, remain open. We first show that one Beltrami direction simultaneously controls all prefix squares. Holomorphic dependence of normalized solutions then turns the chord-kernel average into a first-order change of scale, and a finite entropy estimate controls both the typical scales and every weighted descendant sum. The positivity and the classification of zero coefficients are obtained through the distributional derivative of a Cauchy potential and a local line-propagation argument. Specifically, Section~2 constructs the simultaneous phase; Section~3 computes its first variation; Sections~4 and~5 bound Hausdorff and Assouad dimensions, respectively; Section~6 identifies the zero-coefficient patterns.

\section{Digit measures and uniform chord-kernel estimates}
\subsection{Elementary geometric bounds}
If one coordinate is constant on $D$, replace all its digit values by $(b-1)/2$. The old coordinate of the attractor was constant equal to that digit divided by $b-1$, so this is a translation of the attractor in the constant direction. Centering ensures that the constant coordinate lies in the interior of $Q$. All subsequent arguments use the centered digits. For a word $w$ of length $j$, write $S_w z=b^{-j}(p_w+z)$, with concatenation $S_{wv}=S_w\circ S_v$. The squares $Q_w=S_wQ$ have disjoint interiors at each level; differences of sibling or same-level translations $p_w-p_u$ are integer vectors, also after centering since any altered coordinate is common to all level words. Put $F_n=\bigcup_{|w|=n}Q_w$, so that $F=\bigcap_n F_n$. Let $\nu$ be the uniform independent address measure pushed to $F$, and let $\nu_n=m^{-n}\sum_{|w|=n}\delta_{x_w}$.

For a nonconstant coordinate, the largest probability $q$ of an individual coordinate digit is strictly below one. An interval of length $b^{-l}$ meets at most three closed coordinate mesh intervals of that length, so its measure is at most $3q^l$. For a constant centered coordinate the boundary strips of widths less than $1/2$ have zero mass. Taking a union over the four sides therefore gives, for some $\beta>0$ and a fixed $C$ depending only on $D,b$,
\begin{equation}\label{boundary}
 \nu\{\dist(x,\partial Q)\le h\}\le Ch^\beta\quad(0<h\le1).
\end{equation}
If $r=b^{-n}$, the corresponding bound for $\nu_n$ holds for $r\le h\le1$, since an address point and its $n$-level left endpoint differ by at most $\sqrt2 r$, so it suffices to replace $h$ by $(1+\sqrt2)h$. If this exceeds one, the entire probability is at most $1\le (1+\sqrt2)^\beta h^\beta$. Each rescaled copy of $\nu$ has zero boundary mass by \eqref{boundary}. Thus $\nu(Q_w)=m^{-|w|}$, without double counting along boundaries.

For any $x\in F$ and $0<h\le1$ we have constants $c_1,C_1>0$ with
\[
 c_1 h^s\le\nu(B(x,h))\le C_1 h^s .
\]
The lower bound uses a square containing $x$ whose diameter is at most $h$ and whose side is within a fixed factor of $h$. The upper bound uses the depth whose square side is just smaller than $h$; the ball meets only a bounded number of such squares and each has mass $m^{-|w|}$. This proves the Hausdorff dimension by the mass distribution bound and the mesh covers. It gives the same Assouad dimension using disjoint small relative balls centered on $F$ and the upper bound on the mass of the enclosing ball. In particular $F$ has area zero since $s<2$. The same estimates imply, for $r=b^{-n}$ and $h\ge r$,
\begin{equation}\label{count}
 \#\{w:|w|=n,\ |x_w-z|\le h\}\le C(h/r)^s,
 \qquad |F_n\cap B(z,h)|\le Ch^s r^{2-s}.
\end{equation}
For the first, all the counted squares are contained in $B(z,h+\sqrt2 r)$, with mass $r^s$ each. If the ball meets $F$, center an enlarged ball at a point of $F$ to use the mass upper bound; for large $h$ use total mass one. For the second, squares meeting $B(z,h)$ have left endpoints within $h+\sqrt2r$ and each square has area $r^2$.

\subsection{The asymptotic coefficient and a common phase}
Define $P_{x,y}(\xi)=[(\xi-x)(\xi-y)]^{-1}$ for distinct $x,y$, $K_n=m^{-n}\sum_{|w|=n}P_{x_w,y_w}$ and $K_0=P_{0,1}$. Thus $A_n=K_n-K_0$. Each pole of these individual kernels is simple and locally integrable for area measure. At infinity, the leading $\xi^{-2}$ terms cancel in the difference $A_n$, leaving an $O(|\xi|^{-3})$ bound uniform in $n$, because all endpoints belong to $Q$. Hence $A_n\in L^1(\mathbb C)$ (whereas $K_n$ and $K_0$ individually decay only like $|\xi|^{-2}$). Set $\sigma_n=\pi^{-1}\int|A_n|\dA$. The affine change of variables in the chord kernels gives
\begin{equation}\label{cocycle}
 A_{n+l}=A_n+m^{-n}\sum_{|u|=n} b^{2n}A_l\circ S_u^{-1}.
\end{equation}
The $L^1$ norms scale by the inverse of the factor $b^{2n}$, so $\sigma_{n+l}\le\sigma_n+\sigma_l$. Iterating subadditivity along multiples of a fixed block length and dividing by the total length and then taking the infimum over block lengths proves $\lim_n\sigma_n/n=\inf_n\sigma_n/n=\gamma\ge0$.

Off the compact set $F$ define
\[
 B(\xi)=\int_F(\xi-x)^{-2}\dd\nu(x),\qquad
 \mu_*(\xi)=
 \begin{cases}
 \overline{B(\xi)}/|B(\xi)|,&\xi\in Q\setminus F,\ B(\xi)\ne0,\\
 0,&\text{otherwise}.
 \end{cases}
\]
The kernel is analytic off $F$, so this is measurable and bounded by one. For any measurable $|\mu|\le1$ and word $w$ write
\[
 a_n^\mu(w)=-\pi^{-1}\Re\int_{\mathbb C}\mu(S_w\xi)A_n(\xi)\dA(\xi).
\]
\begin{lemma}\label{phase}
There is a constant $C$ depending only on the digit set and $b$ such that, for all $n$ and all words $w$,
\[
 |a_n^\mu(w)|\le\sigma_n,\qquad
 -\sigma_n\le a_n^{\mu_*}(w)\le-\sigma_n+C,\qquad
 n\gamma\le\sigma_n\le n\gamma+2C.
\]
\end{lemma}
\begin{proof}
First put $G_n=Q\setminus F_n$. We establish
\begin{equation}\label{localapprox}
 \int_{\mathbb C\setminus G_n}|A_n|\dA\le C,\qquad
 \int_{G_n}|K_n-B|\dA\le C.
\end{equation}
For a fixed chord of length $r=b^{-n}$, its kernel integral over the disk of radius $4r$ about its first endpoint is bounded by a fixed finite constant after scaling to the unit chord. For points at distance $h\ge2r$ from this endpoint its modulus is at most $2h^{-2}$. Restricting the far integral to $F_n$ and splitting into rings with radii $h=2^j r$ gives contributions at most $C h^{-2}(2h)^s r^{2-s}\le C (r/h)^{2-s}$ by \eqref{count}, summable because $s<2$. Average over the chords. 

For points outside $Q$ in a fixed bounded disk, integration of the same kernel starting at distance $\max(r,\dist(x_w,\partial Q))$ gives the bound
\[
 C\left(1+\log^+\frac1{\max(r,\dist(x_w,\partial Q))}\right).
\]
Here the near part costs at most the unit-chord integral, and each dyadic ring beyond the larger of the two displayed scales costs at most a constant. The averaged logarithm is uniformly bounded by the boundary estimate for $\nu_n$: integrate its distribution function, using that for radii $h\ge r$ the boundary strip mass is at most $Ch^\beta$, while truncation at $r$ removes smaller scales. The remaining $K_0$ is locally integrable and the difference $A_n$ has its uniform integrable far tail. This proves the first inequality of \eqref{localapprox}.

To prove the second, compare each chord kernel $P_{x_u,y_u}$ to $\int(\xi-S_u x)^{-2}\dd\nu(x)$, whose average over $u$ is $B$. For $|\xi-x_u|=h\ge4r$, the elementary estimate for differences of reciprocal factors is $Crh^{-3}$, since each endpoint and each $S_ux$ is at distance at most $\sqrt2r$ from $x_u$. Its integral over this region is bounded. The chord kernel is already controlled in the near disk. For the other term, $G_n$ is outside $Q_u$, and scaling that near disk to unit scale gives the bound
\[
 \int_F\int_{\substack{|z|\le4\\ z\notin Q}}
                    |z-x|^{-2}\dA(z)\dd\nu(x)
 \le C\int_F\bigl(1+\log^+(1/\dist(x,\partial Q))\bigr)\dd\nu(x).
\]
The inner estimate follows by rings starting at the boundary distance, and the last integral is finite by \eqref{boundary}. This proves the second inequality of \eqref{localapprox} after averaging.

For any prefix $w$ of length $j$ and $z\in Q^\circ\setminus F_n$, the nonzero integer shifts $p_w-p_u$ send $z$ outside $Q$, and hence outside $F$. Self-similarity of $\nu$ gives the following identity at every such $z$, hence almost everywhere in $G_n$: 
\[
 \widetilde B_w(z):=m^j b^{-2j}B(S_w z)
 =B(z)+\sum_{\substack{|u|=j\\u\ne w}}B(z+p_w-p_u).
\]
This identity follows by partitioning the measure into its $j$-level affine copies and using the kernel's degree $-2$. For nonzero shifts $p_w-p_u$ of length at most four, the shifted squares have disjoint interiors from $Q$ and there are only boundedly many such integer shifts. Their integrals over $Q$ are bounded by the same boundary logarithm estimate as above (enlarge the near disk to a fixed radius six). For larger shifts the integrand is bounded by $C|p_w-p_u|^{-2}$. In a dyadic ring of radius $L\ge4$ there are at most $CL^s$ such shifts, by \eqref{count} at scale $b^{-j}$. Summing $CL^{s-2}$ over these rings is uniformly finite. Combining this with \eqref{localapprox} and the local integral of $K_0$ gives
\[
 \int_{G_n}|\widetilde B_w-A_n|\dA\le C
\]
uniformly in $w,n$.

Except for square boundaries of area zero, $S_w(G_n)\subset Q\setminus F$: interior points of the prefix square cannot belong to copies from other prefixes, and the selected points are omitted at depth $n$ in that prefix. Thus $\Re(\mu_*(S_w z)\widetilde B_w(z))=|\widetilde B_w(z)|$. For any complex numbers $A,T$ and a phase $\vartheta$ of modulus at most one with $\Re(\vartheta T)=|T|$, one has $|A|-\Re(\vartheta A)\le 2|A-T|$ by the triangle inequality. Consequently on $G_n$ the loss relative to the optimal phase for $A_n$ is at most $2|\widetilde B_w-A_n|$, and off $G_n$ it is at most $2|A_n|$. The first two estimates of the lemma follow, after division by $\pi$; the arbitrary-phase bound is simply the triangle inequality.

Finally \eqref{cocycle} and substitution give
\[
 a_{n+l}^\mu(w)=a_n^\mu(w)+m^{-n}\sum_{|u|=n}a_l^\mu(wu).
\]
For $\mu_*$ its upper error bound and the lower bound $-\sigma_{n+l}$ imply
$\sigma_{n+l}\ge\sigma_n+\sigma_l-2C$. Iterate this along integer multiples of $n$, divide by the total length and take the multiple to infinity: $\gamma\ge (\sigma_n-2C)/n$. The reverse $n\gamma\le\sigma_n$ follows from subadditivity.
\end{proof}

\section{First variation of normalized chord lengths}
For any measurable $\mu$ with $|\mu|\le1$, let $f_t$ be the standard normalized solution of $\bar\partial f_t=t\mu\partial f_t$ fixing $0,1,\infty$, with complex parameter $|t|<1$. The measurable Riemann mapping theorem and holomorphic dependence for normalized solutions give a unique such map and holomorphic dependence of $f_t(z)$ on $t$ at each finite $z$; the global quasisymmetry control may be taken to be $C\max(r^K,r^{1/K})$ on every fixed parameter subdisk, where $K=(1+k_0)/(1-k_0)$ for $|t|\le k_0<1$. See the formulations in Menssen--Younsi \cite[Theorems 2.2--2.5]{MY}. Conversely, for any competing map of Beltrami norm at most $k>0$, postcomposition with a conformal affine map normalizes it, and it is the normalized map $f_k$ for $\mu=\mu_f/k$. These affine changes leave both dimensions unchanged.

For any word $w$ put $D_w(t)=|f_t(y_w)-f_t(x_w)|>0$. For a suffix $v$ of length $n$ define
\[
 R_{w,v}(t)=\log(D_{wv}(t)/D_w(t))+n\log b.
\]
The complex chord differences are holomorphic and nonvanishing throughout the parameter disk. Thus logarithms of their moduli are harmonic, and $R_{w,v}$ is harmonic with $R_{w,v}(0)=0$. Uniform quasisymmetry on $|t|\le1/2$ bounds every one-step child-parent chord ratio above and below by positive constants depending only on $b$: for the upper bound compare the two child endpoints at the parent endpoint; for the lower bound compare the two parent endpoints at the child endpoint, using the fact that these endpoints lie in the parent square and the child chord length is exactly $1/b$ of the parent length. The triangle inequality in each comparison gives the ratio bounds. Adding the one-step log ratios shows $|R_{w,v}(t)|\le C_D n$ on $|t|\le1/2$.

By the harmonic interior derivative estimates on the smaller disk $|t|\le1/4$, the first derivative and Hessian of $R_{w,v}$ there are bounded by $C_D n$. For example these estimates follow by differentiating the Poisson integral on circles of radius between $1/4$ and $1/2$ about each interior point, with uniform distance from the boundary. Taylor's formula along the real axis therefore yields
\begin{equation}\label{tay}
 R_{w,v}(k)=k X_{w,v}+O_D(nk^2),\qquad
 X_{w,v}=\partial_{\Re t}R_{w,v}(0),\quad |X_{w,v}|\le C_D n,
 \quad 0\le k\le1/4 .
\end{equation}
In fact the chord ratios factor for concatenation, so
$X_{w,vu}=X_{w,v}+X_{wv,u}$. All constants are independent of the prefix, suffix and the measurable coefficient of norm at most one.

\subsection{The normalized first derivative}
We now express $X_{w,v}$ explicitly in terms of the chord kernel $A_n$. The normalized version of $f_t\circ S_w$ is
\[
 g_t(z)=\frac{f_t(S_w z)-f_t(x_w)}{f_t(y_w)-f_t(x_w)}.
\]
It is the normalized solution for the coefficient $t\eta$, where $\eta=\mu\circ S_w$, since the source scaling derivative is positive real. We claim
\begin{equation}\label{V}
 V(z):=\left.\frac{\partial g_t(z)}{\partial t}\right|_{t=0}
 =-\frac{z(z-1)}\pi\int_{\mathbb C}
             \frac{\eta(\xi)}{\xi(\xi-1)(\xi-z)}\dA(\xi).
\end{equation}
A symmetrically extended version of this normalized Ahlfors--Bers kernel appears in \cite[Equation~(2.2)]{HJ}; we include the short derivation for arbitrary bounded measurable $\eta$ to fix signs and normalization.

For fixed compact sets of $z$, the normalized maps are uniformly bounded on a fixed parameter subdisk by their quasisymmetry relative to $0$ and $1$. Cauchy's integral formula in the parameter gives locally bounded difference quotients converging to the derivative uniformly on compact $z$-sets, by the uniform Taylor remainder. For $t\ne0$ those quotients have distributional $\bar\partial$ derivative $\eta\partial g_t$. The latter tends to $\eta$ distributionally: the derivatives $\partial g_t$ are locally uniformly bounded in $L^2$ since $|\partial g_t|^2\le (1-|t|^2)^{-1}J_{g_t}$ and the area of the image of a compact neighborhood is uniformly bounded. The distributional convergence of $g_t$ to the identity thus gives weak local $L^2$ convergence of $\partial g_t$ to one, which can be tested against the bounded $\eta$ times compactly supported smooth functions. This proves $\bar\partial V=\eta$.

The integral in \eqref{V} is absolutely convergent for distinct $0,1,z$, since its poles are simple and its tail is $O(|\xi|^{-3})$. The fundamental solution identity $\bar\partial_z[1/(\pi(z-\xi))]=\delta_\xi$ gives the same distributional derivative $\eta$ for the integral expression: the factors multiplying the kernel evaluate at $z=\xi$ to one. This identity may be used first on finite truncations of the $\xi$ integration and then passed to the limit by local integral convergence, with the far tail uniformly integrable on compact $z$-sets. The expression extends continuously to zero at $z=0,1$. For example as $z\to0$, integration in $|\xi|\le 2|z|$ after scaling has size $O(|z|)$ including the prefactor, integration in $2|z|<|\xi|\le1/2$ is $O(|z|\log(1/|z|))$, and the remaining region costs $O(|z|)$, since the other fixed simple pole is locally integrable. At one the same argument applies.

For $R=|z|>4$, on $|\xi|\le R/2$ the integral expression is bounded by $C R$ times the integral of $1/(|\xi||\xi-1|)$, which is $O(R\log R)$. On the remaining region rescale $\xi$ by $R$. The denominator has two factors comparable to $|\xi|$, and one possible simple pole at $z$, so the bound is $CR$ times a fixed finite integral. The actual derivative is $O(R^{K_1})$ for some $K_1<2$, by using Cauchy's formula on the circle $|t|=k_1$ with $0<k_1<1/3$ and the normalized quasisymmetry power bound: $K_1=(1+k_1)/(1-k_1)<2$ precisely because $3k_1<1$. The difference of the derivative and the integral expression is entire by the distributional Cauchy--Riemann equation, and grows at most as $O(R^{K_1}+R\log R)=o(R^2)$. Cauchy's derivative estimates on large circles then make it an affine function of $z$. It vanishes at zero and one by normalization, hence is identically zero, proving \eqref{V}.

Writing $x=x_v$ and $y=y_v$ for a suffix chord, algebra gives
\begin{equation}\label{diffkernel}
 \frac{y(y-1)/(\xi-y)-x(x-1)/(\xi-x)}
      {(y-x)\xi(\xi-1)}
   =P_{x,y}(\xi)-P_{0,1}(\xi).
\end{equation}
Indeed $z(z-1)/(\xi-z)$, as a function of $z$, equals $\xi(\xi-1)/(\xi-z)-(z+\xi-1)$ by polynomial division. Subtracting the two values and dividing by the chord difference proves the identity. Differentiating the logarithm modulus of the normalized chord at real parameter zero gives $X_{w,v}=\Re[(V(y)-V(x))/(y-x)]$. Thus, for a uniformly chosen suffix of length $n$, \eqref{V}--\eqref{diffkernel} show
\begin{equation}\label{average}
 \E_v X_{w,v}=a_n^\mu(w).
\end{equation}
In particular, the subtraction of $P_{0,1}$ in \eqref{An} reflects the normalization $V(0)=V(1)=0$ and yields global $L^1$ integrability.

\section{A finite entropy estimate and the dimension lower bound}
We use the following form of the exponential-moment inequality for finite sequences. For a finite probability space with positive reference mass $U$, any real variable $Y$ and real parameter $\eta$, write
$D(p\Vert U)=\sum_i p_i\log(p_i/U_i)$ for the relative entropy. Then
\[
 \log\E_U e^{\eta Y}=\max_p\{\eta\E_pY-D(p\Vert U)\}.
\]
Indeed subtract the right-hand objective from the left-hand side; the difference is $D(p\Vert p_{\eta})$ for $p_{\eta}(i)=U_i e^{\eta Y_i}/\E_U e^{\eta Y}$, nonnegative by convexity of $x\log x$, and zero for $p=p_{\eta}$.

Suppose now that $U$ is an independent uniform string law of length $n$, and $Y$ is a sum of adapted increments of conditional mean zero under $U$, each of absolute value at most $L$. For every candidate law $p$, the chain rule decomposes its entropy into the sum over successive conditional entropies, obtained by expanding the logarithms of joint probabilities into logarithms of conditional probabilities. On a particular history with conditional next-step law $q$ rather than the uniform law $u$, the conditional increment has expectation of magnitude at most $L\|q-u\|_1$. Also
$D(q\Vert u)\ge\frac12\|q-u\|_1^2$. To see this, group indices according to $q_i\ge u_i$ or $q_i<u_i$. The log-sum inequality (by convexity of $x\mapsto x\log x$) shows entropy cannot increase after grouping. For the resulting two-point law, the second derivative of the entropy as a function of its first mass is $1/x+1/(1-x)\ge4$, and it and its first derivative vanish at the reference mass. Thus the entropy is at least twice the squared mass difference, equal to half the squared original $\ell^1$ discrepancy. Empty groups give discrepancy zero; endpoints follow by continuity. The conditional contribution to the objective therefore is at most the maximum of $|\eta|Lz-z^2/2$ for $z\ge0$, namely $\eta^2L^2/2$. Summing over histories proves
\begin{equation}\label{entropy}
 \log\E_U e^{\eta Y}\le nL^2\eta^2/2 .
\end{equation}
The same argument applies to fixed-length blocks treated as single letters and to the increments of a bounded-difference conditional-expectation martingale.

Fix an arbitrary candidate direction $\mu$, parameter $0<k\le1/4$ and an integer block length $n\ge1$. Along a uniform independent address, condition on the preceding entire prefix $w$. The conditional expectation of the change of log chord length over the next block is, by \eqref{tay}, \eqref{average} and Lemma~\ref{phase}, bounded below by
\[
 -n\log b-k\sigma_n-C_D nk^2 .
\]
The Taylor remainder constant $C_D$ does not depend on $n$, the prefix $w$, or the permissible direction $\mu$. The centered change has absolute value bounded by $C'_D n$, by the uniform log chord ratio or by \eqref{tay}. Apply \eqref{entropy} to the first $j$ blocks of centered increments and use the exponential Markov bound for both signs. For any fixed $\epsilon>0$ the probability of absolute centered sum greater than $\epsilon jn$ is at most $2\exp(-c_D\epsilon^2j)$: choose $\eta=\epsilon/(C_D'^2n)$ and its negative, so $c_D=1/(2(C_D')^2)$ suffices. This series is summable in $j$. By Borel--Cantelli and intersection over positive rational $\epsilon$, for almost every address $\omega$,
\begin{equation}\label{typical}
 \limsup_{j\to\infty}\frac{-\log D_{\omega|jn}(k)}{jn}
 \le\log b+k\sigma_n/n+C_Dk^2.
\end{equation}
Here $D_\varnothing(k)=|f_k(1)-f_k(0)|=1$ by normalization.

Let $x$ be the address point and $w$ a prefix. Both chord endpoints are within $\sqrt2 b^{-|w|}$ of $x$, and one has image distance at least $D_w/2$ from $f_k(x)$ by the triangle inequality. The inverse quasisymmetry, with this endpoint for comparison, implies
\[
 f_k^{-1}(B(f_k(x),D_w))\subset B(x,C b^{-|w|}).
\]
By the mass bound for $\nu$, the image measure $\lambda=(f_k)_*\nu$ therefore satisfies
$\lambda(B(f_k(x),D_w))\le C' m^{-|w|}$. Here the inverse control constants are uniform for all competing maps at the fixed small distortion bound. Given a small radius $\rho$, stop the address at its first block $jn$ with $D_{\omega|jn}<\rho$. Such a block exists since square diameters tend uniformly to zero and $f_k$ is uniformly continuous on $Q$. The previous block has $D_{\omega|(j-1)n}\ge\rho$, giving
\[
 -\log\lambda(B(f_k(x),\rho))\ge (j-1)n\log m-\log C'.
\]
The first strict stop also gives $-\log\rho\le-\log D_{\omega|jn}$, and $j\to\infty$ as $\rho\downarrow0$ since each finite chord has positive length. Combining with \eqref{typical}, for almost every address the lower local dimension of the image measure is at least
\[
 \liminf_{\rho\downarrow0}\frac{\log\lambda(B(f_k(x),\rho))}{\log\rho}
 \ge\frac{\log m}{\log b+k\sigma_n/n+C_D k^2}.
\]
Because this conclusion concerns only the image point, it holds for $\lambda$-almost every point by the address pushforward, including points with multiple addresses. Any strictly smaller positive exponent $\theta$ is a Hausdorff dimension lower bound: on a positive-measure subset there is a common sufficiently small radius threshold below which all such ball masses are at most $\rho^{\theta}$. A cover of that subset by small sets can be recentered at meeting points of the subset, increasing radii by at most a factor two, so summing the mass bounds yields a positive lower bound on the $\theta$-dimensional cover cost. Let $\theta$ increase to the displayed lower bound. Finally let the fixed block length $n\to\infty$, using the coefficient limit and uniform remainder constants. This proves for every permissible map
\begin{equation}\label{lowerdim}
 \dim_H f_k(F)\ge\frac{\log m}{\log b+k\gamma+C_Dk^2}.
\end{equation}

\section{Uniform descendant bounds and full Assouad dimension}
Now fix the direction $\mu_*$ from Section~2 and take its normalized maps $f_k$. Fix a prefix $w$, a uniform suffix $v$ of length $n$, and reveal its digits one by one. The conditional-expectation martingale of the quantity $X_{w,v}$ of \eqref{tay} at time $i$ is
\[
 X_{w,v|i}+a_{n-i}^{\mu_*}(w(v|i)),
\]
with $a_0=0$. Indeed the variation is additive in word concatenation, and the remaining digits are independent uniform, so \eqref{average} applies conditional on the first $i$ digits. Lemma~\ref{phase} gives
$a_l^{\mu_*}(u)=-l\gamma+O_D(1)$ uniformly in every prefix and every length, including zero. Hence consecutive martingale values differ by a uniformly bounded amount: their explicit prefix increment is a bounded one-step $X$ by \eqref{tay}, and the difference of the two conditional tail averages is $\gamma+O_D(1)$. Apply \eqref{entropy} to the centered martingale differences to get
\[
 \log\E_v e^{\eta (X_{w,v}-a_n^{\mu_*}(w))}\le C_D n\eta^2 .
\]
From the definition of $R$ and \eqref{tay}, for every real exponent $\theta\in[s/2,s+1]$,
\begin{align}
 \log\sum_{|v|=n}(D_{wv}(k)/D_w(k))^{\theta}
 &\le n\log m-\theta n\log b + \theta k a_n^{\mu_*}(w)+C_Dnk^2\notag\\
 &\le n\bigl[\log m-\theta(\log b+k\gamma)+C_D' k^2\bigr]+C_D''k.\label{pressure}
\end{align}
In the first inequality, exponentiating the Taylor error contributes at most $C_D \theta nk^2$, and the exponential martingale estimate with $\eta=\theta k$ contributes at most $C_Dn\theta^2 k^2$; these are uniformly bounded by the displayed error since $\theta$ lies in a fixed bounded interval. The second inequality uses the uniform tail mean estimate. Thus for sufficiently small $k>0$ choose
\[
 \theta=\frac{\log m+(C_D'+1)k^2}{\log b+k\gamma}\in[s/2,s+1].
\]
Then the bound in \eqref{pressure} is $-nk^2+C_D''k$. Summing the exponential bound over $n\ge1$ and adding the root gives a deterministic constant $C_k<\infty$ such that, uniformly in $w$,
\begin{equation}\label{subtree}
 \sum_{v\text{ finite}}(D_{wv}/D_w)^{\theta}\le C_k.
\end{equation}
Here and below the empty suffix is allowed, and the map parameter $k$ is fixed.

We prove directly that \eqref{subtree} gives the full Assouad dimension bound. Quasisymmetry relative to the two parent chord endpoints gives $\diam f_k(Q_w)\le C_0D_w$, with $C_0\ge2$ independent of $w$. As shown before \eqref{tay}, each one-step chord ratio is bounded below by a positive constant $c_0$, which can be decreased to lie below one. Since $D_w$ need not decrease monotonically along branches, we construct the cover using first stopping times.

For $0<R<1$, stop every address at its first prefix with $D_w\le R$. As $D_{\varnothing}=1$, every stop has a parent scale strictly above $R$, giving $c_0R<D_w\le R$. There are finitely many possible stop nodes, because the images of level-$j$ cubes have diameters tending to zero uniformly with $j$. These nodes are incomparable by ancestry and their original squares have disjoint interiors. In an arbitrary image ball of radius $R$, consider all the stopped pieces that meet it and choose one of smallest source side $h$, with meeting point $f_k(x)$. The two image endpoints of this selected chord are separated by $D_w>c_0 R$, so one has image distance at least $c_0 R/2$ from $f_k(x)$. Its source distance from $x$ is at most $\sqrt2h$. Comparing from $f_k(x)$ by inverse quasisymmetry, all the other meeting points in the image ball have source distance at most $Ch$ from $x$ (their image distances are at most $2R$). Each hit source square has side at least $h$ and contains a square of side $h$ containing its meeting point, obtained by choosing a descendant mesh square even at a boundary. These selected source squares have disjoint interiors and lie in a ball of radius $(C+\sqrt2)h$, so area comparison bounds their number by a constant independent of the scales and ball. Thus only boundedly many outer pieces are met.

Within each outer piece at node $w$ of chord length at most $R$, stop the descendants on their addresses at the first chord length at most $\rho/C_0$, for any $0<\rho<R$. If the outer piece already has chord length at most this threshold, it is covered by one ball of radius $\rho$. Otherwise every inner stop has chord length greater than $c_0\rho/C_0$ and image diameter at most $\rho$. By \eqref{subtree} the number of inner stopping pieces is at most
$C_k(C_0 R/(c_0\rho))^{\theta}$. This bound also covers the single-ball case: the empty suffix contributes one to \eqref{subtree}, so $C_k\ge1$, and $C_0R/(c_0\rho)>1$. Combining with the uniform bound on outer pieces proves
\[
 N_\rho(B(z,R)\cap f_k(F))\le C_k'(R/\rho)^{\theta}.
\]
For $R\ge1$, start at the root instead and apply the same inner stopping argument, or use one ball when $\rho$ exceeds the root image diameter. Thus $\dim_A f_k(F)\le\theta$ with no restriction on the relative inner and outer scales. Together with \eqref{lowerdim}, the definition of the infima gives
\begin{equation}\label{squeeze}
 \frac{\log m}{\log b+k\gamma+C_D k^2}
 \le d_H(k)\le d_A(k)\le\dim_A f_k(F)
 \le \frac{\log m+(C_D'+1)k^2}{\log b+k\gamma}.
\end{equation}
The same lower bound holds for $\dim_H f_k(F)$. Expanding the positive denominators near $k=0$ yields the stated two first-order formulas and the simultaneous realization. Since the original set has both dimensions $s$, the formulas also hold at $k=0$.

\section{Vanishing of the coefficient and rigidity}
We prove that the zero coefficient has precisely the classification in Theorem~\ref{main}. In addition to the first-order behavior, we will prove rigidity for arbitrary quasiconformal distortion by a separate lower bound for all the exceptional patterns.

\subsection{A locally finite derivative of the Cauchy potential}
Assume $\gamma=0$. By Lemma~\ref{phase}, $\sup_n\|A_n\|_{L^1(\mathbb C)}<\infty$. Hence $K_n=A_n+K_0$ has locally uniformly bounded $L^1$ norms. Define the locally integrable Cauchy potential
\[
 U(z)=\pi^{-1}\int (z-x)^{-1}\dd\nu(x).
\]
It is locally integrable by Tonelli applied to the absolute value of the locally integrable kernel, uniformly over $x\in Q$. With $\partial=(\partial_1-i\partial_2)/2$ and $\bar\partial=(\partial_1+i\partial_2)/2$, the fundamental solution identity gives $\bar\partial U=\nu$ in distributions. Likewise set $U_n(z)=\pi^{-1}\int(z-x)^{-1}\dd\nu_n(x)$. The measures $\nu_n$ converge weakly to $\nu$ because address point errors are bounded by $\sqrt2 b^{-n}$; convolution against the locally integrable kernel gives distributional convergence $U_n\to U$ and uniformly locally bounded $L^1$ norms (integrate the kernel against a compactly supported test function to obtain a continuous function of $x$).

With $r=b^{-n}$, the two denominators of the chord kernel differ by $r$ in the real direction. Algebra yields
\[
 \frac{1}{\pi}K_n(z)=\frac{U_n(z-r)-U_n(z)}{r}.
\]
For a smooth compactly supported test function $\varphi$, the right side pairs with $(\varphi(z+r)-\varphi(z))/r$, which tends to $\partial_1\varphi$ uniformly on a fixed compact neighborhood. The local integral bound on $U_n$ and its distributional convergence therefore show $K_n/\pi\to-\partial_1 U$ in distributions. As the $K_n$ have uniformly locally bounded integral, this limit is a locally finite complex measure (bound its action by the sup norm on every compactly supported test function and use the Riesz representation theorem). Therefore
$T=\partial U=\partial_1 U-\nu$ is also a locally finite complex measure.

The self-similar measure identity for $\nu$ gives
$U=(b/m)\sum_{d\in D} U\circ S_d^{-1}$. Differentiation in distributions, with the constant positive similarity ratio, yields the measure identity
\begin{equation}\label{Tmeasure}
 T=m^{-1}\sum_{d\in D}(S_d)_*T.
\end{equation}
For example, when paired with a test function, the inverse-map derivative supplies a factor $b$ and the area change provides $b^{-2}$, canceling the initial $b$. Off $F$ the potential is analytic, so $T$ has a smooth density there. Decompose the locally finite measure as $T=g\,\mathrm dA+T_s$, with $g\in L^1_{\mathrm{loc}}$ and $T_s$ singular with respect to area. The singular part is supported on compact $F$, so it is finite. Each similarity preserves absolute continuity and singularity relative to planar area. The finite sum of the singular pushforwards is supported on the finite union of their null supports, while the remaining sum is absolutely continuous. Uniqueness of the Lebesgue decomposition therefore gives $T_s=m^{-1}\sum_{d\in D}(S_d)_*T_s$.

Write $c=T_s(F)$. We claim $T_s=c\nu$. Iterate \eqref{Tmeasure} to depth $j$ and pair with a continuous compactly supported function $\varphi$. On each $Q_w$, the oscillation of $\varphi$ tends uniformly to zero as $j\to\infty$. Thus
\[
 \left|\int\varphi\dd T_s -
 c m^{-j}\sum_{|w|=j}\varphi(x_w)\right|
 \le\|T_s\|_{\mathrm{TV}}\sup_{|w|=j}
             \operatorname{osc}_{Q_w}\varphi\longrightarrow0 .
\]
Since $\nu_j$ converges weakly to $\nu$, this proves the claim. Commutativity of distributional partial derivatives gives
$\bar\partial T=\partial\bar\partial U=\partial\nu$, so
\begin{equation}\label{distribution}
 (\partial-c\bar\partial)\nu=\bar\partial g.
\end{equation}

\subsection{Blow-up inside a retained square}
The union $F_j$ has area tending to zero: its area is $m^j b^{-2j}$. As $g$ is integrable on the fixed compact square, $\int_{F_j}|g|\dA\to0$. The same-level squares have disjoint interiors, so for each $j$ there is a word $w_j$ with length $j$ and
\[
 m^j\int_{Q_{w_j}}|g|\dA\le \int_{F_j}|g|\dA .
\]
Indeed the mean of the quantities on the left over uniform words is the area integral on the right. Pair \eqref{distribution} with $\varphi\circ S_{w_j}^{-1}$ for fixed $\varphi\in C_c^\infty(Q^\circ)$. Only the interior of that retained square enters. The exact self-similar measure there is $m^{-j}(S_{w_j})_*\nu$, by the disjoint interiors and support of the test function. Derivatives of the test scale by $b^j$, so the left side of the test pairing is
$b^j m^{-j}\langle (\partial-c\bar\partial)\nu,\varphi\rangle$. The right side is at most $C_\varphi b^j \int_{Q_{w_j}}|g|\dA$ in modulus. Divide by $b^j m^{-j}$ and take $j\to\infty$. It follows that
\begin{equation}\label{localinvar}
 (\partial-c\bar\partial)\nu=0\quad\text{in }Q^\circ .
\end{equation}
The same sequence of squares works for all compactly interior test functions since the bound is independent of them except for their explicit derivative constant. 

Since $\nu$ is real, separating the real and imaginary coefficient vectors of $(\partial-c\bar\partial)$ in \eqref{localinvar} yields a nonzero real vector $e$ with $\partial_e\nu=0$ in $Q^\circ$. At least one coefficient vector is nonzero because the two complex coefficients $(1-c)/2$ and $-i(1+c)/2$ cannot both vanish. Therefore the support of $\nu$ contains the whole chord in $Q$ parallel to $e$ through every interior point of $F$. To verify this, take two points $x,y$ on such a chord in the interior with $x\in F$. Their connecting segment is a compact subset of the interior. For sufficiently small smooth nonnegative bump functions supported in a ball about $x$, translate along the segment to $y$ and differentiate their integrals against $\nu$. The derivative is the action of $\partial_e\nu$ up to a constant and sign, hence zero; the initial integral is positive when the bump is positive near $x$, since $x$ is a support point. Thus $\nu$ has support points arbitrarily close to $y$. Since the support is closed, $y\in F$. Finally include boundary endpoints by closure. This proves the entire chord property.

\subsection{Line propagation and the list of patterns}
If one coordinate is constant on the digit set, the centered attractor lies in a middle line of $Q$, and $\nu(Q^\circ)=1$ by \eqref{boundary}. Any chord through an interior support point must be contained in that middle line, so the chord property implies that $F$ is the entire middle line. Looking at the first-level open intervals along that line forces a full row or a full column in the original digits. We may therefore suppose both coordinates of the digit set are nonconstant. The digit squares then use the original integral coordinates.

Suppose that one of the chords from the preceding subsection crosses a vertical side of $Q$ in its relative interior. A chord meeting the right vertical side is transverse to it, since the chord starts at an interior point. In every retained first-level square that is not in the rightmost column, the image of this chord under its digit map reaches the right edge in the relative interior. Take an interior point on this rescaled chord; its full chord in the ambient square $Q$ is in $F$, so extending it across that edge enters the interior of the immediate right neighbor. Therefore that neighbor must also be retained, since an interior support point lies in a retained first-level square. There exists at least one retained square not in the rightmost column by nonconstancy. In its immediate right neighbor, pull the crossing segment back by that neighbor's similarity: the segment lies in $S_d F$ in the interior of that square, so it gives in the unit square a chord of the same direction meeting the left edge in its relative interior. Thus the same propagation law applies to left neighbors of all retained squares not in the leftmost column. Starting at any retained square and repeating left and right, the whole row containing it is retained. If instead the first chord met the left side, the argument is reversed. \par Consequently every nonempty row is complete and $F=[0,1]\times\mathcal C$, where $\mathcal C$ is the one-dimensional digit set of retained row positions. Since $m<b^2$ at least one row is missing; $\mathcal C$ has length zero by the elementary level interval counts. If a segment in direction $e$ through an interior support point had nonzero vertical component, its vertical projection would contain an interval in $\mathcal C$, a contradiction. Thus $e$ is horizontal. If a chord meets the relative interior of a horizontal side, the identical argument interchanging coordinates gives a union of complete columns and a vertical $e$.

In the remaining case, each chord through an interior support point has endpoints only at the corners of $Q$. A segment between corners through the interior must be one of the two full diagonals. Its direction determines which one, and since $e$ is fixed every interior support point lies on that same diagonal. The boundary has zero measure by \eqref{boundary}, so the support is the closure of its interior part: every neighborhood of any support point has positive measure, hence meets the interior support. The chord property and this closure show $F$ is exactly the full diagonal. Every retained square has an interior support point because its rescaled measure gives mass one to its interior. Conversely every first-level square whose interior is met by the diagonal must be retained. Exactly the $b$ diagonal squares meet these interiors. This proves the claimed digit classification from $\gamma=0$.

\subsection{No reduction of the exceptional patterns}
We next prove that the exceptional sets cannot have their dimension lowered by any quasisymmetric embedding into any metric space. This implies the requisite ambient quasiconformal lower bound. For a full diagonal (or full row or column alone), the set is a nondegenerate line segment and any homeomorphic image contains a nondegenerate connected continuum of dimension at least one: its distance map to one endpoint is 1-Lipschitz and maps the continuum onto a set containing the interval between zero and the endpoint distance. This gives the desired bound as $s=1$.

For a union of complete rows, write $F=[0,1]\times\mathcal C$ as above. If the number of retained rows is $r_0$, put $\alpha=\log r_0/\log b=s-1$. The uniform digit probability $\tau$ on $\mathcal C$ satisfies the upper ball estimate $\tau(B(t,h))\le C h^\alpha$, by intersecting at most a fixed number of grid intervals at the depth matching $h$. For $r_0=1$ use the point mass and $\alpha=0$. The product of uniform Lebesgue mass on the interval with $\tau$ is the uniform address measure $\nu$ considered earlier and has the two-sided $s$-power ball bounds there. Coordinate exchange gives the analogous statement for a union of full columns.

Let $f$ be an arbitrary quasisymmetric embedding of $F$ into a metric space, and write $Y=f(F)$. The images of the two endpoints of each horizontal segment have a common positive distance lower bound $a>0$, by compactness of the family of endpoint pairs and the fact that $f$ is a continuous injection. We show that every sufficiently fine cover of $Y$ by balls has a positive lower bound on the sum of their $s$-th powers of radii. Recenter the balls at intersecting points of $Y$ and double radii if necessary. Compactness gives a finite subcover (using open balls, or arbitrarily small enlargements of closed balls with arbitrarily small additional total power cost). Order its balls by decreasing radii and greedily choose disjoint balls $B_i=B(f(x_i),r_i)$: every discarded ball meets a chosen ball of no smaller radius, so the triple dilates $3B_i$ cover $Y$.

Write $\delta_i=\diam f^{-1}(3B_i\cap Y)$ using the Euclidean source distance. If $\delta_i>0$, some point of this preimage lies at source distance at least $\delta_i/3$ from $x_i$ by the triangle inequality and the definition of diameter. Quasisymmetry at $x_i$ implies that the relative source ball of radius $c_f\delta_i$ about $x_i$ is contained in $f^{-1}(B_i\cap Y)$: choose $c_f>0$ such that $\eta(3c_f)<1/3$, and compare all points within that source radius with the point at distance at least $\delta_i/3$ whose image lies within $3r_i$. The preimages of the disjoint selected balls are disjoint. For sufficiently fine covers the $\delta_i$ are uniformly small by inverse uniform continuity; the lower mass bound on the source then gives
\[
 \sum_i\delta_i^s\le C_f\sum_i\nu(f^{-1}(B_i\cap Y))\le C_f.
\]
Terms with $\delta_i=0$ contribute zero to this bound.

For any $y\in\mathcal C$, the image of the horizontal segment $[0,1]\times\{y\}$ is connected and its endpoint distance is at least $a$. The sum of the diameters of the triple balls meeting this segment's image is at least $a$, by projecting the image onto the distance coordinate from its first endpoint. Each such diameter is at most $6r_i$. The set of $y$ for which the segment meets the $i$-th triple ball is contained in a source-coordinate interval of diameter at most $\delta_i$, hence has $\tau$ outer measure at most $C\delta_i^\alpha$. In fact the set of heights is relatively open: if $f(x,y_0)\in3B_i$, continuity at this fixed $x$ gives $f(x,y)\in3B_i$ for all sufficiently close retained heights $y$. For $\alpha=0$ we have $s=1$ and the height law is a Dirac mass, giving the bound one even when $\delta_i=0$. If $\alpha>0$, zero diameter gives a singleton of zero $\tau$ mass because of the positive-power ball bound. Integrate the segment inequality in $y$ to get
\[
 a\le C\sum_i r_i\delta_i^\alpha.
\]
For $s>1$ use H\"older with conjugate exponents $s$ and $s/(s-1)$, and the bound on the $\delta_i$ sum:
\[
 a\le C\left(\sum_i r_i^s\right)^{1/s}
             \left(\sum_i\delta_i^s\right)^{(s-1)/s}
      \le C_f'\left(\sum_i r_i^s\right)^{1/s}.
\]
For $s=1$ the integrated inequality directly yields a positive lower bound on $\sum_i r_i$. Therefore any original sufficiently fine ball cover (which contains, after recentering and dilation, the selected family) has $s$-power cost bounded below. Arbitrary Hausdorff covers can be replaced by balls of comparable diameter centered at meeting points. It follows that $\mathcal H^s(Y)>0$ and the image Hausdorff dimension is at least $s$. This proves the rigidity for all exceptional patterns.

If an exceptional pattern had $\gamma>0$, inequality \eqref{squeeze} would give for sufficiently small positive $k$ a map with full Assouad dimension strictly less than $s$, contradicting the just-proved Hausdorff lower bound. Thus its coefficient must be zero. Conversely, for any pattern not in the list, the chord classification from $\gamma=0$ implies $\gamma>0$; the same inequality gives strict reduction for every sufficiently small positive $k$. This completes Theorem~\ref{main}. In the standard carpet the middle row and middle column intersect the retained set but are not full, and there are eight digits rather than the three of a diagonal. Hence Corollary~\ref{carpet} follows. Finally, in the trivial cases $m=1$ and $m=b^2$, no planar homeomorphism lowers the dimension: a singleton always has dimension $0$, while a homeomorphic image of $[0,1]^2$ contains a nonempty open set and hence has dimension $2$.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}